\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\usepackage{hyperref}
\definecolor{link}{HTML}{174B65}
\hypersetup{colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
  pdftitle={Eleven suppressed vertices in the prime graph of an odd perfect number},
  pdfauthor={Thomas J. Rademaker}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dd}{\operatorname{deg}}
\newcommand{\ssu}{\cite{S}}
\newcommand{\nl}{\cite{NL}}
\newcommand{\zs}{\cite{Z}}
\newcommand{\subh}[1]{\subsection*{#1}}
\newcommand{\key}[1]{\par\smallskip\noindent#1\par\smallskip}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\title{\bfseries Eleven suppressed vertices in the prime graph\\of an odd perfect number}
\author{Thomas J. Rademaker\\[2pt]\small Independent researcher, Sydney, Australia}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Let \(N\) be an odd perfect number. Join primes \(p,q\) dividing \(N\) when \(p\ne q\) and either divides the divisor sum of the other's exact prime power. We give a proposed computer-assisted proof that no path in this graph contains eleven consecutive vertices of degree two outside the Euler prime and \(3\). Together with bounds on leaves and branch vertices, this gives \(\omega(N)\le 34c-22+2e\), where \(c\) is the cycle rank and \(e\) indicates that the Euler prime is a leaf. The argument reduces a long path to alternating prime row lengths \(v_p(N)+1\). A congruence for a prime divided by the square of another prime then permits two Pad\'e approximations and an exact finite check. A Lean 4 formalisation verifies the local arithmetic obstruction and selected graph lemmas. The passage from an odd perfect number to the local configuration is proved in the text.
\end{abstract}
\section{The graph and the long-path problem}

Suppose that \(N\) is odd and \(\sigma(N)=2N\), where \(\sigma\) includes the number itself. Write \(a_p=v_p(N)\), \(n_p=a_p+1\), and
\[
 G_n(t)=1+t+\cdots+t^{n-1},\qquad S_p=G_{n_p}(p).
\]
Draw one vertex for each prime dividing \(N\). Draw \(p\to q\) if \(q\) is an odd prime dividing \(S_p\), with weight \(v_q(S_p)\). By multiplicativity, every target divides \(N\) and incoming weights at \(q\) sum to \(a_q\). Merge opposite arrows to define the undirected degree.

The unique prime with odd exponent is the Euler prime \(Q\). Call the other primes regular. Following Sussman \ssu, retain \(Q\), the vertex 3 if present and all vertices of degree other than two. The remaining vertices are \emph{suppressed}. Each is a regular prime at least 5 with two neighbours.

\begin{theorem}\label{main}
There is no path containing eleven consecutive suppressed vertices. This also holds for the internal vertices of a chain that returns to its starting retained vertex. Let \(c=|E|-|V|+1\), and let \(e=1\) if \(Q\) has degree one, \(e=0\) otherwise. Then the number of distinct prime divisors of \(N\) satisfies
\[
                         \omega(N)\le 34c-22+2e.
\]
\end{theorem}

The problem is Sussman's Open Problem 11.9 \cite{S}. His Proposition 5.4 gives the numerical deduction assuming three structural inequalities and a bound for the number of internal vertices. We prove the structural inequalities separately in Sections 10--11. A path here has distinct internal vertices. In particular, an edge cannot be traversed repeatedly to increase the length of a path.

The proof of the path bound has two parts. Sections 2--5 force alternating row lengths and deal with the endpoints and the shorter length \(3\). Section 6 isolates a local obstruction involving four consecutive receivers. Sections 7--9 prove that obstruction using two approximations and finite enumerations. The finite ranges are derived from the equations, so the argument assumes no bound on the size of \(N\). A bound on \(c\) would still be needed to bound \(\omega(N)\) absolutely. The existence of odd perfect numbers remains open.

Sussman's graph, cut argument, low-degree approximations and conditional count are used below with attribution. Section 12 specifies the scope of the formal verification and the checks needed to reproduce the calculation.

\section{What degree two forces}
Since \(\prod_p S_p=2N\), exactly one row is even. This is the row with odd exponent. Grouping adjacent terms in it shows \(Q\equiv a_Q\equiv1\pmod4\). For a regular vertex \(p\), both \(S_p\) and \(n_p\) are odd. No row sends an arrow to its own prime, since \(S_p\equiv1\pmod p\).

\subh{Orders and repeated contributions}
Write \(\ord_q(p)\) for the multiplicative order of \(p\) modulo \(q\). For any divisor \(j>2\) of \(n_p\), Zsigmondy's theorem \zs\ gives a prime at which \(p\) has order \(j\). Such a prime divides \(S_p\). The exceptional bases and indices in \cite[Theorem 13]{Z} do not arise for \(p\) odd and \(j>2\). If \(n_p\) is even, an odd prime dividing \((Q+1)/2>1\) gives order 2 as well. Thus
\[
 \dd(p)\ge\tau(n_p)-1,
 \qquad \dd(p)\ge\tau(n_p)\quad\text{if }\ord_q(p)=1\text{ for a neighbour }q,
\]
where \(\tau\) counts divisors. A suppressed vertex therefore has length an odd prime or its square.

If a suppressed prime \(t\) sends to \(p\), let \(h=\ord_p(t)\). When \(h=1\), the lifting-the-exponent formula gives \(v_p(S_t)=v_p(n_t)\). The order-one bound forces \(n_t=p\), so the weight is 1. When \(h>1\), we have \(h\mid n_t\) and \(h\mid p-1\), so \(p\nmid n_t\). In this case \(v_p(S_t)=v_p(t^h-1)\). In particular
\[
 v_p(S_t)\ge2\quad\Longrightarrow\quad p\nmid n_t,\qquad
 t^{n_t}\equiv1\pmod{p^2}.\tag{1}
\]

\subh{The interior length is prime}
Let \(p\) and both neighbours be suppressed. Suppose \(n_p=\ell^2\) with \(\ell\) prime. The factors \(G_\ell(p)\) and \(G_\ell(p^\ell)\) require different primes of orders \(\ell\) and \(\ell^2\). The former order cannot occur in the second factor, since a prime of order \(\ell\) exceeds \(\ell\) and the second factor reduces to \(\ell\) there. Thus the two factors are \(x^b,z^d\) respectively, with \(x,z\) the two neighbours. Now
\[
 v_p(x^b-1)=1,\qquad v_p(z^d-1)=\ell.
\]
The equalities follow by subtracting the constant term from the respective geometric sums. Any return weight from \(x\) is at most 1, and from \(z\) at most \(\ell\). Indeed in the nontrivial-order case the order divides \(b\) or \(d\), respectively, and the previous paragraph applies. This supplies at most \(1+\ell<\ell^2-1\) copies of \(p\), a contradiction.

\subh{An input of weight one}
If both edges at such a \(p\) are reciprocal, at least one incoming weight is 1. Otherwise raise \(S_p=x^b z^d\) to \(n_xn_z\) modulo \(p^2\). By (1) the result is 1, whereas \(S_p\equiv1+p\) and \(p\nmid n_xn_z\). The two weights are therefore \(1,n_p-2\). With only one input its weight is \(n_p-1\).

\section{One-way edges can occur only near an end}
Take eleven consecutive suppressed primes \(p_1,\ldots,p_{11}\). All one-way edges inside this block have a common orientation, as in \ssu, Lemma 4.2. Indeed, between two opposite one-way edges a nonempty regular block would have either no arrows leaving the block or none entering it. The product of its rows divided by its prime-power product is strictly between 1 and 2, by multiplicativity and proper divisibility in \(N\). With no outgoing arrows it is at most 1, and with no incoming arrows it is an integer. Reverse the list if necessary so all one-way edges point right.

\begin{lemma}\label{edge} A one-way edge ending at \(y=p_i\), \(2\le i\le8\), cannot be followed by a reciprocal edge.
\end{lemma}
\begin{proof}
Write the next three vertices as \(z,w,v\). Assume a reciprocal edge to \(z\). Then \(S_y=z^f\), \(n_y=r\) is prime and \(f\) is odd, by the square case of Ljunggren's theorem \nl. The only odd-length square solution for a prime base has base 3, excluded by suppression. In this proof the reductions modulo a prime square use the first-order method of \cite[Section 4]{S}.

Since \(z\) receives an even total, \(w\) also supplies \(z\). Thus \(f=1\) or \(n_z-2\) by Section 2. In either case \(\gcd(f,n_z)=1\). Since \(z^f\equiv z^{n_z}\equiv1\pmod y\), we get \(z\equiv1\pmod y\), \(n_z=y\), and \(S_z=yw^d\) for \(d\ge1\).

\textbf{Case \(f=1\).} Here \(z=G_r(y)>\max(y,r)\). The weight from \(w\) to \(z\) is \(y-2\ge3\). Raise \(S_z\) to \(r n_w\) modulo \(z^2\). Using (1) and \(y^r=1+(y-1)z\) gives \(r\equiv y-1\pmod z\). The two sides are positive, smaller than \(z\) and of opposite parity.

\textbf{Case \(f=y-2\).} We have \(z\ge2y+1\) and \(r>y\), since \((2y)^{y-2}>\tfrac54 y^{y-1}>G_y(y)\). The order of \(y\) modulo \(z\) is \(r\) by the prime length and \(z>y\). Thus \(w^d\equiv y^{-1}\pmod z\) has order \(r\). As \(w\) sends to \(z\), \(r\mid n_w\), whence \(n_w=r\) by Section 2. Also \(w\ge2y+1\) since \(w\ne y\) divides \(G_y(z)\).

If \(d\ge r-2\), the bounds \(yw^{r-2}<\tfrac54 z^{y-1}\) and \(z^{y-2}<\tfrac54 y^{r-1}\), with \(r\ge y+2\), give
\[
 \frac wy< (5/4)^{(2+1/(y-2))/y}\; y^{(1+1/y)/(y-2)}.
\]
This decreasing function is below \(11/5\) at 5 and below 2 at 7. Indeed, raising the two endpoint comparisons to \(y(y-2)\) reduces them to
\[
 (5/4)^{2y-3}y^{y+1}<B^{y(y-2)}
 \quad\text{for }(y,B)=(5,11/5),(7,2).
\]
The logarithm of the bound is a sum of decreasing positive terms, since \(\log y/(y-2)\) decreases for \(y\ge5\). Both ranges contradict \(w\ge2y+1\).

By Section 2 the input \(d\) at \(w\) belongs to \(\{1,r-2,r-1\}\). Hence \(d=1\). Now \(w=G_y(z)/y>z\), and \(v\) supplies \(r-2\) copies of \(w\). Write \(S_w=zv^j\) and raise to \(y n_v\) modulo \(w^2\). By (1) and \(z^y=1+(z-1)yw\), we get \(y(z-1)\equiv y\pmod w\), impossible. \end{proof}

\section{Alternation and a forced run}
Three consecutive one-way edges would make the row at the first target equal to a single prime raised to the full even exponent of the second target. This contradicts \nl. A one-way edge ending at \(p_i\) for \(i\le7\) would therefore be followed immediately, or after one more one-way edge, by a reciprocal edge. Section 3 excludes both options. Hence the edges within \(p_1,\ldots,p_7\) are reciprocal.

Let \(J\) be the index of the first one-way target within the list, or 12 if none exists. Put \(m=\min(J-1,10)\). Positions 2 through \(m\) have prime length. Those through \(m-1\) have two reciprocal edges. Position \(m\) does too if \(J=12\). Otherwise it receives everything from the left.

\subh{Alternating prime lengths}
At an index \(3\le i\le m-1\), write the three primes as \(x,y,z\) in order. In \(S_y=x^a z^b\), the exponent \(a\) lies between 1 and \(n_x-1\), and likewise for \(b\). The orders modulo \(y\) of \(x^a,z^b\) are equal since their product is 1 there. They are the orders of \(x,z\) themselves, since \(n_x,n_z\) are prime and both neighbours send to \(y\).

If both orders were 1, then both neighbours would exceed \(y\) and each would supply \(y\) once. But \(n_y=3\) would give \(S_y=y^2+y+1<xz\). So
\[
 n_x=n_z=\ord_y(x)=\ord_y(z),\qquad y\equiv1\pmod{2n_x}. \tag{2}
\]
The lengths in positions 2 through \(m\) alternate. They are distinct. Otherwise for their common value \(r\), positions 3, 4 and 5 would all be 1 modulo \(r\). Then \(r\mid S_{p_4}\) but neither neighbour is \(r\).

\subh{Adjacent high weights cannot point both ways}
Call weight at least 2 heavy. Suppose two adjacent vertices \(x,y\) in positions 2 through \(m\) send heavy weights \(f\) to \(y\) and \(b\) to \(x\). Each has another outgoing arrow, by the orientation and their position. Set \(g_x=n_x-b,\ g_y=n_y-f\). Both gaps are 1 or 2 by Section 2. If \(b=2\) then \(g_x=1\), and similarly for \(f=2\). In particular \(g_x/b,g_y/f\le2/3\).
\[
 0<\frac{x^{n_x}+y^{n_y}-1}{x^b y^f}
 <\frac{x^{g_x}}{y^f}+\frac{y^{g_y}}{x^b}.
\]
The left fraction is integral. The numerator vanishes modulo \(x^b\) because \(x^b\mid y^{n_y}-1\), and similarly it vanishes modulo \(y^f\). Since \(x^b<\tfrac14 y^{n_y-1}\) by the other target of \(y\), which is at least 5, the first term on the right is less than \(4^{-2/3} y^{(2g_y-2-f)/3}<1/2\). The other term is bounded symmetrically. This is impossible.

\section{Excluding length three}
Suppose one alternating length is 3. Choose the vertex \(z\) of the other length \(s\ge5\) in position 4 or 5. The two incoming weights at \(z\) are 1 and \(d=s-2\). Denote the neighbour sending \(d\) by \(y\) and the other by \(w\). Write \(x\) for the other neighbour of \(y\). These vertices all lie in positions 2 through 7. Both \(y,w\) are in positions 3 through 6, have length 3 and have two incoming arrows, so
\[
 S_z=yw,\qquad S_y=x^a z^d,\qquad S_w=zV,\qquad
 a\in\{1,s-2,s-1\}.
\]
Here \(V\) is odd. In particular \(w\) sends once to \(z\) because \(y\) sends \(s-2\) times, and \(S_z\) has no other targets. The order of the vertices along the segment is \(x,y,z,w\) or its reverse. The last option for \(a\) covers a target with just one input. By (2) both \(x,z\) have order \(s\) modulo \(y\).

\textbf{If \(a=d\)}, then \((xz)^d\equiv1\pmod y\) implies \(xz\equiv1\pmod y\) because \(\gcd(d,s)=1\), contradicting \((xz)^d=y^2+y+1\).

\textbf{If \(a=s-1\)}, then \(xz^2\equiv1\pmod y\). For \(s\ge7\), \((xz^2)^2\le S_y\), contradicting \(xz^2\ge y+1\). For \(s=5\), the same congruence implies \(x^2\equiv z\pmod y\). Yet \(S_y=x^4z^3\) gives \(x^2,z<y\), and \(z\) is prime.

\textbf{If \(a=1\)}, then \(x\equiv z^2\pmod y\). At \(z\), cube \(S_z=yw\) modulo \(z^2\). Since \(y^3\equiv1\pmod{z^2}\) and \(w^3=1+(w-1)zV\), we get \((w-1)V\equiv3\pmod z\). Also \((w-1)(w+2)\equiv-3\pmod z\), so \(z\mid V+w+2\). If \(w<z\), then \(z\ge w+2\) and \(V=(w^2+w+1)/z<w\). The positive even number \(V+w+2\) is then less than \(2z\), a contradiction.

Thus \(w\ge z+2\) and \(y=G_s(z)/w<z^{s-2}\). Both \(z^d\) and \(y\) are odd, so \(z^d\ge y+2\) and \(x=G_3(y)/z^d<y\). As \(z^2\ne x\), we have \(z^2=x+hy\) with \(h>0\). Since \(G_3(y)\ge z^3\), we have \(z<y\). Thus \(z<y<z^2\) and \(h<z\). Now \(G_3(y)<z^4\) gives \(x<z\). Reduction modulo \(z^2\) now gives
\[
 0\equiv h^2 G_3(y)\equiv x^2-hx+h^2\pmod{z^2}.
\]
The final expression is positive and at most \(\max(x,h)^2<z^2\), finishing this case.

\subh{Five receivers in a row}
Both lengths are now at least 5. Label each position 2 through \(m\) by the side supplying its unique heavy input. A right label followed by a left label is impossible by Section 4. If \(J=12\), nine labels contain five consecutive identical ones. More precisely, the label at 6 forces either left labels throughout 2--6 or right labels throughout 6--10. Otherwise the final label is left, so all are left. Even discarding that final position leaves at least five. Read such a run so the heavy inputs come from the left. All five positions have two reciprocal edges.

\section{A small rational number modulo a large power}
Choose the five receivers at the start of the list of labels, or at its end read backwards. This is possible since the labels consist of a left block followed by a right block. In this reading choose four consecutive receivers \(u,x,y,z\) from the five, starting at the first or second so their lengths are \(r,s,r,s\), with \(5\le r<s\). Write \(v\) for the vertex immediately before \(u\) in this reading.

All the chosen vertices are suppressed, including \(v\). For the run 2--6 the index of \(v\) is 1 or 2, and the indices of \(x,y,z\) are in 3--6. For the reversed run 10--6 these ranges are 11 or 10 and 6--9 respectively, with \(m=10\). The primes \(x,y,z\) occupy positions covered by (2). Hence
\[
 x,z\equiv1\pmod{2r},\qquad y=ks+1,\quad k\ge2\ \text{even}.
\]
The letter \(k\) here is a local parameter. Set \(d=s-2\). Each heavy receipt leaves just one copy to come from the opposite side. For some \(a\ge1\) this gives
\[
 \underbrace{S_u=v^a x^d}_{\text{at }u},\qquad
 \underbrace{S_x=u y^{r-2}}_{\text{at }x},\qquad
 \underbrace{S_y=x z^d}_{\text{at }y}.\tag{3}
\]

\begin{proposition}\label{four}
The three rows in (3) are incompatible with the conditions above and (1) at the heavy input from \(v\).
\end{proposition}
We prove Proposition~\ref{four} in the rest of this section and Sections 7--9. The precise, slightly weaker hypotheses used in Lean are listed in Section 12.

\subh{Bounding the numerator and denominator}
The heavy input from \(v\) gives \(v^{n_v}\equiv1\pmod{u^2}\) and \(u\nmid n_v\). Raise \(S_u\) to \(s n_v\) modulo \(u^2\) and substitute \(x^s=1+(x-1)u y^{r-2}\). Cancelling \(n_v\) gives
\[
 s\equiv d(x-1)y^{r-2}\pmod u.
\]
The expression on the right exceeds \(s\). Hence \(u<d(x-1)y^{r-2}\). Applying (3) twice now shows
\[
 x^d<d\, y^{2r-4},\qquad z^d<\frac{5}{4x}y^{r-1},\qquad
 \max(x,z^2)<y^{\,2(r-1)/d}<y^2. \tag{4}
\]
For the first inequality combine \(x^{s-1}<S_x=u y^{r-2}\) with \(u<d x y^{r-2}\) and cancel \(x\). For the last use \(d<y^2\) and \(s\ge r+2\).

\subh{Lifting the ratio}
Use rational numbers with denominators prime to \(y\). The equality \(xz^d=G_r(y)\) and \(z^s\equiv1\pmod y\) give \(x\equiv z^2\pmod y\). If \(s\ge2r\), (4) puts both below \(y\), which would make the prime \(x\) a square. Hence \(s<2r\). Also \(z\ne s\), since \(G_r(y)\equiv r\not\equiv0\pmod s\).

\key{Writing \(X=x/z^2\), we have \(X\equiv1\pmod y\) and
\[
 X^d=\frac{x^s}{G_r(y)^2}\equiv(1-y)^2\pmod {y^{r-2}}. \tag{5}
\]
Indeed \(x^s\equiv1\) by (3). A \(d\)-th root congruent to 1 modulo \(y\) is unique at every precision, since \(y\nmid d\). Indeed, the difference quotient of the \(d\)-th power map at two such roots is congruent to \(d\) modulo \(y\).}

\section{Restricting the two length parameters}
\subh{An integer form of the binomial calculation}
We first justify the use of a rational exponent at finite precision. Suppose \(X\equiv1\pmod y\), \(X^v\equiv(1-y)^u\pmod{y^{m+1}}\) and \(y\nmid v\). Define
\[
 D_m(u,v,T)=\sum_{j=0}^m \frac{m!}{j!}v^{m-j}(-T)^j
                          \prod_{h=0}^{j-1}(u-hv).
\]
Then \(D_m(u,v,y)\equiv m!v^m X\pmod{y^{m+1}}\).
To see this, choose \(b\ge0\) with \(vb\equiv1\pmod{y^{m+1}}\). The binomial theorem gives \(X^{y^j}\equiv1\pmod{y^{j+1}}\) by induction. Therefore \(X\equiv(1-y)^{ub}\) to the required precision. Replacing \(u\) in \(D_m\) by \(v(ub)\) leaves it unchanged modulo \(y^{m+1}\), and the ordinary binomial expansion proves the assertion. This works also when \(u,v\) depend on \(y\).

\subh{Three fixed orders}
We approximate \((1-T)^{2/d}\) at \(T=0\) using polynomials \(P_i,Q_i\), for \(i=1,2,5\). The first two are the polynomials of \ssu, Lemma 4.5, up to a common sign. Define \(C_1=1,C_2=2,C_5=4\). The coefficient of \(T^j\), \(0\le j\le i\), in \(P_i\) (plus) or \(Q_i\) (minus) is
\[
 \frac{(-1)^j}{C_i}\binom{2i-j}{i}\frac{i!}{j!}\,d^{i-j}
 \prod_{h=i-j+1}^i (hd\pm2).
\]
These are integers. For \(i=5\) the factorial quotient covers 4 for \(j\le3\), and the two even indices in the product cover it for larger \(j\). Direct multiplication gives
\begin{align*}
 Q_i(T)(1-T)^{2/d}-P_i(T)&=O(T^{2i+1}),\\
 P_i(1)=C_i^{-1}\prod_{h=1}^i(hd-2),\qquad
 Q_i(1)&=C_i^{-1}\prod_{h=1}^i(hd+2).
\end{align*}
Here \(O(T^j)\) means vanishing of lower formal coefficients. Section 12 details the exact polynomial checks. Take \(2i+1\le r-2\). Since \(y>2i+1\), all needed denominators are units modulo \(y\). Use \(D_{2i}(2,d,y)\) in the preceding identity and multiply by \(z^2\) to obtain
\[
 y^{2i+1}\mid Q_i(y)x-P_i(y)z^2.\tag{6}
\]
This integer is nonzero. Modulo \(s\), substitute \(d=-2\) and \(y=1\). All three \(Q_i\) vanish. In the same order the \(P_i\) reduce to \(-4,12,-5760\). In each use \(s>2i+2\) so \(s\nmid P_i(y)\), and \(z\ne s\).

\subh{Three size bounds}
The terms evaluated at \(y\) alternate and increase in magnitude. The ratio of the preceding magnitude to the current one is at most \(i(i+1)d/((d-2)y)<1\) in each use below. For \(i=5\), the tightest of the three estimates, use \(d\ge15,\ y\ge35\). Thus \(P_i(y),Q_i(y)\) have the same sign and magnitudes at most their leading terms. For a separate check, put \((d_0,y_0)=(5,15),(9,23),(15,35)\) respectively. After \(d=d_0+b,\ y=y_0+c\), both signed polynomials \((-1)^iP_i,(-1)^iQ_i\) and their differences from the respective upper bounds below have nonnegative coefficients and positive constant terms. The file \texttt{Bounds.lean} verifies these expansions.

\textbf{If \(r=5\)}, then \(s=7\) and \(y\ge29\) by primality. For \(i=1\) both magnitudes are below \(7y\). By (4), \(x^5<5y^6\), \(z^5<(5/44)y^4\), so \(x,z^2<y^2/7\). Indeed \(5\cdot7^5<29^4\) and \((5/44)^2\,7^5<29^2\). This contradicts (6).

\textbf{If \(r\ge7\)}, take \(i=2\). Both magnitudes are below \(s^2 y^2\), forcing \(y<s^2\) by (4) and (6). Thus \(k<s\).

\textbf{If \(r\ge13\)}, take \(i=5\), so \(s\ge17\). The leading magnitudes are at most \(30s^5 y^5\) since \(hd+2\le hs\). By (4) and (6), \(y^4<30s^5\), so \(k^4<30s\).

\section{When the larger length is large relative to k}
It remains to consider \(7\le r<s<2r\). We treat \(y>120k^3\). We then have \(s>19\) and \(r\ge11\), so (5) is available modulo \(y^7\).

The exponent \(2/d\) can itself be written as \(2k/(y-1-2k)\). This allows a second approximation whose coefficients depend on \(k\) alone. Put \(a=2k+1\) and
\[
 F(T)=(1-T)^{2k/(T-a)},\qquad C=6a^2(8k+5).
\]
Use the polynomials
\begin{align*}
 P(T)&=C-6a(4k^2+13k+8)T+(68k^2+49k+17)T^2,\\
 Q(T)&=C-6a(20k^2+23k+8)T+(48k^3+80k^2+55k+17)T^2.
\end{align*}
Expanding by the formal binomial theorem through degree six gives
\[
 Q(T)F(T)-P(T)=-\frac{kR}{15a^3}T^5-\frac{kU}{30a^4}T^6+O(T^7),
\]
where
\begin{align*}
 R&=144k^4+808k^3+411k^2+42k+10,\\
 U&=960k^5+5152k^4+6576k^3+2387k^2+218k+41.
\end{align*}
For a direct check, write \(C_*=720(T-a)^6\). The identity needed here is
\[
 T^7\mid 30a^4\big[Q(T)D_6(2k,T-a,T)-C_*P(T)\big]
            + C_*kT^5(2aR+TU)
\]
in \(\mathbb Z[k,T]\). An explicit quotient is checked in \texttt{Degree6.lean}. At \(T=y\), \(y-a=k(s-2)\). Raising (5) to the \(k\)-th power gives precisely the hypotheses of the integer binomial calculation in Section 7 with \(u=2k,\ v=y-a,\ m=6\). Both \(C_*(y)\) and \(30a^4\) are units at \(y\). We conclude that
\[
 30a^4\big[Q(y)x-P(y)z^2\big]+ky^5 z^2(2aR+yU)\equiv0\pmod{y^7}.
\]

\subh{Why the approximation must be exact}
For \(k\ge2\), both quadratic coefficients are positive and below \(120k^3\). The absolute linear and constant coefficients are below \(600k^3\), and the quadratic coefficients exceed \(68k^2\). Thus at \(y>120k^3\) both values are positive and below \(120k^3y^2<y^3\). Equivalently, expand \(P,Q,120k^3y^2-P,120k^3y^2-Q\) after setting \(k=2+b,\ y=120k^3+1+c\). Every coefficient is nonnegative and each constant term is positive. By (4), \(Q(y)x-P(y)z^2\) is strictly between \(-y^5\) and \(y^5\). The expansion makes it divisible by \(y^5\), so it vanishes.

Since \(y\nmid kz\), cancellation in the displayed congruence now gives
\[
 y^2\mid 2aR+yU,\qquad b=R/y\in\mathbb Z,\qquad y\mid U+2ab.
\]
Here \(0<b<6k\) by \(R<720k^4\). Subtract \((180k-44)R\) from \(27(U+2ab)\) to obtain another multiple of \(y\),
\[
 A=139124k^3+74973k^2+5934k+1547+54(2k+1)b.
\]
We have \(0<A<180000k^3\). Thus \(0<A/y<1500\). But \(b\equiv10\) and \(A/y\equiv2087\pmod k\) since \(y\equiv1\pmod k\). Consequently \(k<2087\). Section 9 checks the remaining integers.

\section{The finite remainder}
\textbf{Large \(y\).} For every even \(2\le k<2087\) and every \(1\le b\le6k\) with \(b\equiv10\pmod k\), form \(R,U\) from Section 8. Keep only \(b\mid R\), \(y=R/b>120k^3\), \(y\equiv1\pmod k\). Of 6,258 pairs, 629 remain. None satisfies \(y\mid U+2(2k+1)b\). This check even allows composite \(y\).

\textbf{Small \(y\).} Suppose \(y\le120k^3\). Then \(s\le120k^2\). If \(s>19\), we have \(r\ge13\) since \(s<2r\) and both are odd primes. Thus \(k^4<30s\le3600k^2\), giving \(k<60\). For \(s\le19\) use \(k<s\). We use the following slightly enlarged domain.
\[
 \begin{gathered}
 k\in\{2,4,\ldots,60\},\qquad 11\le s\le120k^2,\quad k<s,\quad
 s\le19\ \text{or}\ k^4<30s,\\
 s\text{ and }y=ks+1\text{ both prime.}
 \end{gathered}
\]
It contains 20,013 pairs \((k,s)\). For each put \(H=y^2,\ M=y^5\). Let \(T\) be the residue \((1-y)^e\bmod M\) with \(de\equiv2\pmod{y^4}\), \(d=s-2\). It is the unique root of (5) modulo \(M\) congruent to 1 modulo \(y\). By (4)--(5) we would need
\[
 x\equiv Tz^2\pmod M,\qquad 0<x,z^2<H.
\]
\subh{A short certificate for each pair}
Start with \((a,h)=(M,0)\), \((b,j)=(T,1)\). While \(b\ge H\), let \(q=\lfloor a/b\rfloor\) and simultaneously replace the two vectors by
\[
 (b,j),\qquad (a-qb,h-qj).
\]
The resulting vectors in every case satisfy
\[
 a\equiv Th,\quad b\equiv Tj\pmod M,\quad |aj-bh|=M,\quad
 0<b<H\le a,\quad hj<0,\quad |j|\ge H.
\]
They form a basis of the integer solutions to \(X_1\equiv TX_2\pmod M\), by the determinant or by reversing the steps. For two nonzero coefficients of equal sign, the first coordinate has magnitude at least \(a\). For opposite signs, the second has magnitude at least \(|j|\). A single nonzero coefficient also violates a bound. Hence no pair works.

For example, \(k=2,s=11\) gives \(y=23,\ T=3519668\) and \(H=529\). The certificate is \((1089,2423),(37,-5828)\). Its absolute determinant is \(6436343=23^5\). All 20,013 certificates are included in \texttt{scripts/bases.csv}.

\key{\textbf{Conclusion.} The alternatives exhaust (5). This proves Proposition~\ref{four} and excludes the proposed block of eleven. The proof used only vertices inside the block and the cut argument on Section 3. The two retained endpoints of a maximal chain may coincide.}

\section{Branches next to regular leaves}
For completeness, we prove the three inequalities in \cite[Eq.~(26)]{S}. They are independent of Sections 3--9. Write \(d_y=\dd(y)\), and let \(t\) count regular leaves at \(y\). A branch has degree at least 3. The graph is connected. In a component without \(Q\), incoming totals would make the row product equal to the prime-power product, though each row strictly exceeds its prime power. There are at least three vertices since \((3/2)(5/4)<2\).

\subh{The local degree requirement}
As in \ssu, Lemma 5.1, a regular leaf \(x\) has \(S_x=y^b\), and \(y\) supplies all \(a_x\) copies of \(x\). Write \(f=\ord_x(y)\). Then \(f\mid b,\ f\mid n_y\) and \(v_x(y^f-1)=1\), since \(v_x(y^b-1)=1\). Lifting gives
\[
 v_x(n_y)=a_x\quad(f=1),\qquad v_x(n_y)=a_x-1\quad(f>1).
\]
For \(t>0\), if some leaf has order 1 then \(d_y\ge3\cdot2^{t-1}\) by Section 2. Otherwise the order of the smallest leaf contributes a prime smaller than every leaf, so \(d_y\ge2^{t+1}-1\). In particular every regular leaf meets a branch. For each branch these bounds imply
\[
 d_y-2\ge\max(1+t,2t) \tag{7}
\]
except possibly when \(t=1,d_y=3\), where the shortfall is one.

\subh{Covering the shortfall}
At such an exception \(a_x=2\), since \(a_x\ge4\) would force more than three neighbours by the valuation formulas. Now \(x^2+x+1=y^b\), and Theorem NL(ii) in \nl\ forces \(b=1\) for odd \(x\). Hence \(y=x^2+x+1\), \(f=1\), and \(n_y=x^2\) by \(\tau(n_y)\le3\). With \(\Phi\) denoting a cyclotomic polynomial, we obtain
\[
 \Phi_x(y)=x z^h,\qquad \Phi_{x^2}(y)=x w^j,\qquad z\ne w.
\]
Each factor contains \(x\) exactly once by lifting, and each needs its own primitive prime. The prime of order \(x\) cannot divide \(\Phi_{x^2}(y)\) since this factor is \(x\) modulo that prime.

The leaf supplies one of \(x^2-1\) copies of \(y\), so one of \(z,w\), say \(v\), supplies at least four. Write its factor as \(xv^b\), reusing \(b\). We have \(v^b\equiv x^{-1}\pmod y\) of order 3 and
\[
 x^3=1+(x-1)y,\qquad (xv^b)^3\equiv1+3y\ \text{or}\ 1\pmod{y^2}.
\]
Neither \(4-x\) nor \(1-x\) vanishes modulo \(y\). Dividing the second congruence by \(x^3\) therefore gives \(v_y(v^{3b}-1)=1\). The same holds with exponent \(\ord_y(v)\), a multiple of 3 dividing \(n_v\). Lifting now gives \(4\le v_y(S_v)=1+v_y(n_v)\), hence \(3y^3\mid n_v\).

\section{From local restrictions to the cycle rank}
Assign each exception on Section 10 to one such \(v\). If \(j\ge1\) branches choose \(v\), their distinct primes contribute cubes to \(n_v\). Its \(t\) regular leaves contribute separate factors. If \(t=0\), the factor 3 is additional because each assigned prime is at least 13. Therefore
\[
 \tau(n_v)\ge4^j2^{\max(1,t)},\qquad
 d_v-2\ge4^j2^{\max(1,t)}-3\ge\max(1+t,2t)+j.
\]
In particular \(v\) is a branch and cannot itself be exceptional. Let \(B,L,e\) count branches, regular leaves and Euler leaves respectively. Summing (7) with these compensations and using \(c=|E|-|V|+1\) in the undirected graph gives
\[
 2c-2+L+e=\sum_{d_v\ge3}(d_v-2)\ge\max(B+L,2L).
\]

\subh{Edges already joining retained vertices}
Let \(D\) count original edges between retained vertices. Every regular leaf meets a branch. An Euler leaf \(Q\) does too. Indeed \(n_Q=2\) by the degree bound, and \(Q=2y^h-1\) for its neighbour \(y\). If \(y\) had degree two with other neighbour \(w\), then \(S_y=Qw^b\) with \(b\ge0\). If \(w\) supplied nothing to \(y\), then \(a_y=h\) and \(S_y<Q\). Otherwise \(w\) has odd order modulo \(y\), contradicting \(w^b\equiv-1\pmod y\).

Let \(z=1\) if 3 is present with degree two and 0 otherwise. If \(z=1\) and neither neighbour were retained, each supplier to 3 would be a regular degree-two prime congruent to 1 modulo 3. Its length must be divisible by 3, hence equal to 3 by the order-one bound. Each supplies one copy, forcing \(a_3=2\) and both neighbours to supply. Now \(S_3=13\), so 13 is one such neighbour. Since \(S_{13}=3\cdot61\), its second copy must come from 61. As \(\ord_{13}(61)=3\), the length at 61 is divisible by 3, and \(61\equiv1\pmod3\) forces it to supply 3. But then \(S_{61}=3\cdot13\cdot97\), contradicting degree two. This adds an edge distinct from the leaf edges. Thus
\[
 B,L\le2c-2+e,\qquad D\ge L+e+z.
\]

\subh{The numerical consequence}
Let \(t=1\) if \(Q\) has degree two, otherwise 0. There are \(V_0=B+L+e+t+z\le4c-2+2e\) retained vertices, since \(e+t\le1\). Suppression preserves connectivity and cycle rank, allowing loops and parallel edges. The number of new edges is \(V_0+c-1-D\le3c-2\). By Section 9 each absorbs at most ten vertices. Applying \cite[Proposition 5.4]{S},
\[
 \boxed{\ \omega(N)\le V_0+10(3c-2)\le34c-22+2e.\ }
\]

\section{Verification and scope}

\subh{What the formal statement assumes}
The \href{https://github.com/thomasjrademaker/odd-perfect-number-paths/tree/4a4f08d690cd7c1981d5b1313dba907738d68888}{accompanying Lean project} uses Lean and Mathlib 4.19.0. Its principal theorem, \href{https://github.com/thomasjrademaker/odd-perfect-number-paths/blob/4a4f08d690cd7c1981d5b1313dba907738d68888/OPN/Bridge.lean#L116}{\texttt{OPN.fourReceiverExclusion}}, assumes that \(r,s,x,y,z\) are prime, \(5\le r<s\), \(x\ge11\), \(y\ne x,z\), and \(y=ks+1\) for an even integer \(k\ge2\). In addition it takes natural numbers \(u,w,A\) with \(u>0\), \(\gcd(u,w)=1\), and
\begin{align*}
 A^w&\equiv1\pmod{u^2},&
 A x^{s-2}&\equiv u+1\pmod{u^2},\\
 x^s&=(x-1)u y^{r-2}+1,&
 y^r&=(y-1)x z^{s-2}+1,\qquad z^s\equiv1\pmod y.
\end{align*}
It concludes \emph{False}. In (3), take \(A=v^a\) and \(w=n_v\). The hypotheses follow from (1)--(3), including \(x\ge 2r+1\). In particular the theorem derives the bounds in (4), the lifting in (5), and the restrictions on \(k\). It requires no precomputed table of roots.

The project also verifies the reciprocal-prefix and five-receiver deductions from their local rules, the opposing-weight contradiction, the final quadratic inequality in the length-three case, and the arithmetic of contraction. The derivation of these rules from the divisor graph, the full endpoint analysis and the leaf estimates in Sections 10--11 remain mathematical arguments in the text. This is a partial formalisation of Theorem~\ref{main}.

\subh{Finite evaluation and replication}
Two closed Boolean checks use \texttt{native\_decide}. These are \texttt{OPN.allRows} and \texttt{OPN.allLarge}. The main Lean theorem therefore uses \texttt{Lean.ofReduceBool} as well as the standard foundational axioms shown by \texttt{Check.lean}. The formal large check uses \(b=(10\bmod k)+jk\), \(0\le j<6\), dropping zero. When \(k\mid10\), it omits the unnecessary endpoint \(6k\). The Python count in Section 9 includes that endpoint. Both cover \(0<b<6k\).

From the project directory, run \texttt{lake update}, \texttt{lake exe cache get}, \texttt{lake build}, and \texttt{lake env lean Check.lean}. The following commands require only the Python standard library (version 3.9 or later).
\begin{center}
\texttt{python3 scripts/verify.py}\qquad \texttt{python3 scripts/audit.py}
\end{center}
The first program uses a prime sieve and regenerates the certificates in memory. Passing \texttt{--write} also writes \texttt{scripts/bases.csv}. The second reconstructs the required pairs by trial division, computes each root from a fourth-degree binomial expansion and checks the stored vectors. It checks the complementary range by testing \(A\) directly and enumerates the admissible orientations separately. The two implementations are cross-checks from the same project.

The first program also tests the series identities by exact rational interpolation. For the first approximation the coefficient of \(T^j\) in the difference, multiplied by \(d^j\), has degree at most \(i+j\le3i\) in \(d\). For the second, multiplying the coefficient of \(T^j\) in \(F\) by \(a^j\) gives degree at most \(j\) in \(k\), by expansion of \(\exp((2k/(T-a))\log(1-T))\). The bound after multiplication by \(Q\) is \(j+3\le9\). The sample counts \(3i+1\) and \(10\) therefore suffice. Lean instead checks explicit polynomial identities with the denominators cleared.

\subh{Use of AI}
OpenAI's ChatGPT and Codex were used extensively to develop the mathematical argument, draft and revise the manuscript, write the Lean and Python code, and run the checks. The computer checks described above do not constitute independent human review.

\medskip
\noindent\small This article is licensed under the \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International licence (CC BY 4.0)}.
\end{document}